\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathcal E}
\title{Conditional generation of the closed Jacobi diagram algebra by polywheels of three wheel sizes}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 4, 2027}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Conditional generation of the closed Jacobi diagram algebra by polywheels of three wheel sizes}}
\begin{document}
\maketitle
\begin{abstract}
In 2003 Nieper-Wißkirchen asked whether closed polywheels generate the rational algebra of closed Jacobi diagrams.
We give a conditional affirmative answer. Take any list of wheels with two, four or six spokes and sum over all pairings of their spokes. These sums generate the algebra under the presentation and cutting isomorphism of OpenAI XIV and the wheel identities of OpenAI XV, including its Gaussian formula for lists of length at least two in every weight.
A recurrence for Gaussian moments shows that four- and six-spoke wheels span the connected part modulo the triangle variable above weight one. Appending a two-spoke wheel supplies the multiples of that variable by induction.
Among sets of at most three positive even sizes, weights one and thirteen force exactly these sizes even without the Gaussian formula.
Under the full hypotheses, generation extends Nieper-Wißkirchen's proof of Sawon's linearity conjecture to all connected closed diagrams.
Lean proves the algebraic implications assuming a direct sum grading, a presentation, wheel rules and, for sufficiency, rational polynomial division and radial moment identities. We give the graph interpretation, translation of the inputs and applications on paper.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
A closed Jacobi diagram is a finite trivalent graph with a cyclic order at
each vertex. Its weight is half its vertex count. Work over $\Q$ modulo
antisymmetry (AS) and the Jacobi (IHX) relation. Reversing one cyclic
order changes the sign, and IHX relates the three local trees joining
four ends. Disjoint union makes the quotient an algebra $\mathcal A$
with unit the empty graph~\cite[Definition 4]{N}. Write
$\mathcal A_p^{\rm conn}$ for the subspace spanned by connected diagrams
of weight $p$. A wheel of size $2j$ has a cycle of $2j$ vertices
(a digon for $j=1$) and one free spoke at each vertex. Use the cyclic
orders from the plane with all spokes pointing outwards.

\begin{center}
\begin{tikzpicture}[line width=.8pt]
\foreach \n/\offset in {2/0,4/3,6/6}{
  \begin{scope}[shift={(\offset,0)}]
  \ifnum\n=2 \draw (0,0) circle (.45);\else
  \draw (90:.45) \foreach \i in {2,...,\n} {-- ({90+360*(\i-1)/\n}:.45)} -- cycle;
  \fi
  \foreach \i in {1,...,\n}{
    \draw[blue!65!black] ({90+360*(\i-1)/\n}:.45) -- ({90+360*(\i-1)/\n}:.86);
    \fill ({90+360*(\i-1)/\n}:.45) circle (1.6pt);}
  \end{scope}}
\end{tikzpicture}

\small The three wheels before pairing. Blue segments are free spokes.
\end{center}

For a nonempty list $P$ of positive integer half-sizes, the closed polywheel
$C_P$ sums all pairings of the free spokes, joining each pair to make
an edge. Its weight is $p=\sum_{j\in P}j$. Its connected part $D_P$
sums just the pairings giving connected graphs. We distinguish positions
even for equal wheels. For example, $C_{(1)}$ is a theta graph and
$C_{(1,1)}=D_{(1,1)}+D_{(1)}^2$~\cite[Examples 5--6]{N}.

In Nieper-Wißkirchen's convention~\cite[Definitions 9--10]{N} each
tilded wheel is the negative of ours. For a list of length $\ell(P)$,
$\widetilde C_P=(-1)^{\ell(P)}C_P$ and
$\widetilde D_P=(-1)^{\ell(P)}D_P$. This preserves generation but
matters for the numerical values in Section~5.

Sawon showed that the linear span of closed polywheels is proper
\cite[Remark 7]{N}. The question in~\cite[Remarks 7--8]{N} allows
products as well. Through weight five, polywheels and products of
necklace graphs span~\cite[\S5.1 and Appendix A]{Sawon}. Taking $m=k$
in Sawon's Proposition~14 expresses each necklace using polywheels and
products of smaller necklaces, giving generation inductively.

OpenAI XX~\cite[\S16.1, after (16.1)]{XX} reports full column rank
for the connected closure coefficients in weights one through ten.
Thus the rows for all partitions of each weight span the full
coordinate space for the connected diagrams. That calculation uses
interpolation from OpenAI XV~\cite{XV}. We restrict the parts to
$1,2,3$ in every weight and use XV's separate Gaussian formula.

We state the three algebraic implications separately. Use the graded
data of Section~\ref{sec:input}, with connected space $V_p$, algebra
$\operatorname{Sym}_{\Q}V$ and full closures defined by the partition
sum below. Write $H$ for the presentation and wheel rules, and $G$
for the rational Gaussian identities without a weight bound. In the
diagram interpretation $V_p$ corresponds to $\mathcal A_p^{\rm conn}$
and the full closures to $C_P$.

\begin{theorem}\label{thm:main}
Assume $H$ and $G$. For a set $S$ of at most three positive half-sizes,
the full closures of nonempty lists with parts in $S$ generate
$\operatorname{Sym}_{\Q}V$ as a rational algebra if and only if
$S=\{1,2,3\}$.
\end{theorem}

\begin{theorem}\label{thm:connected}
Assume $H$ and $G$. In every positive weight $p$, the connected
insertions of lists with parts in $\{1,2,3\}$ and sum $p$ span $V_p$.
\end{theorem}

\begin{theorem}\label{thm:necessary}
Assume $H$ alone. Consider a set $S$ of at most three positive half-sizes.
If the full closures of nonempty lists with parts in $S$ generate
$\operatorname{Sym}_{\Q}V$ as a rational algebra, then $S=\{1,2,3\}$.
\end{theorem}

Appending a two-spoke wheel multiplies an insertion by a nonzero
scalar times the triangle variable $t$. Thus lower weights account
for all multiples of $t$. Modulo $t$, the Gaussian formula reduces
the problem to moments. A recurrence gives a triangular change of
basis to the moments of four- and six-spoke wheels.

\section{From pairings to insertions}\label{sec:input}
Unique decomposition into connected components makes the free graph
algebra symmetric on connected graphs. Each AS or IHX move acts in one
component, since each local IHX tree connects all four boundary ends.
The relations thus generate precisely the ideal of the connected linear
relations, multiplication adjoining arbitrary other components. Hence
$\mathcal A$ is the symmetric algebra on the connected quotient. The
components of a pairing partition the labeled wheels. Conversely,
choosing a connected pairing on each block gives one pairing with that
partition. Thus
\[
 C_P=\sum_{\pi}\prod_{U\in\pi}D_{P|U},
\]
where $\pi$ runs over set partitions of the positions. Subtracting
the terms with several blocks and inducting on length expresses $D_P$
in the algebra of full closures on sublists.

Cutting at a trivalent vertex leaves three legs for insertion.
OpenAI XIV~\cite[Theorem 1.1 and Lemma 2.3]{XIV} gives a presentation
of Vogel's insertion algebra $\Lambda$ and the isomorphism
$A\mapsto A\theta$. Following XV~\cite[\S24.1]{XV}, we rescale it to
\[
 \operatorname{cl}\colon\Lambda_{p-1}\longrightarrow
 \mathcal A_p^{\rm conn},\qquad A\longmapsto A\theta/2\quad(p>0).
\]
The presentation gives a graded surjection $\varphi\colon R\to\Lambda$,
where
\[
 R=\Q[t]+r\Q[t,r,s],\qquad |t|=1,\quad |r|=3,\quad |s|=2.
\]
Choose $p_P\in R_{p-1}$ lifting $\operatorname{cl}^{-1}(D_P)$.
Thus $D_P=\varphi(p_P)\theta/2$ and the lift represents twice
XIV's cut. The digon gives $-\theta$ in this normalization.

For the algebraic statements take a rational vector space $V$ with
a linear map $\varphi\colon R\to V$, an endomorphism $T$ and
representatives $p_P\in R$ indexed by multisets of nonnegative integers.
Set $V_p=\varphi(R_{p-1})$ for $p>0$ and $V_0=0$.
Assume $V$ is the direct sum of these spaces.
For any nonempty list of positive half-sizes, the connected insertion
is $d_P=\varphi(p_P)$. Define the full
closure by the partition sum above with $d_P$ in place of $D_P$
inside $\operatorname{Sym}_{\Q}V$.

Hypothesis $H$ requires $T\varphi(q)=\varphi(tq)$ on the monomials
of $R$, and for some fixed $g,k_0,l_0\in\Q[t,r,s]$,
\[
 \ker\varphi\subseteq (trg k_0,trg l_0)\subseteq tr\Q[t,r,s]\subseteq tR.
\]
For nonempty lists of positive parts of sum $p$, it also requires
$p_P\in R_{p-1}$ and the wheel rules of XV~\cite[\S24.1]{XV},
\[
 d_{(1)}=-2\varphi(1),\qquad d_{(P,1)}=-4pT(d_P).
\]
Consequently $V/TV$ identifies as a graded vector space with
$R/tR=\Q+r\Q[r,s]$, shifting degrees by one. No reduction of
nilpotents is involved. Indeed the grading makes $\varphi$ surjective,
and $T\varphi(R)=\varphi(tR)$, whose preimage is $tR$ by the kernel
inclusion.

For $i=1,2,3$ put $x_i=a_i^2$, $z=\sum x_i$, $w=x_1x_2x_3$ and
\[
 B=2\sum x_i^2-z^2=\prod_{\epsilon,\delta=\pm1}(a_1+\epsilon a_2+\delta a_3).
\]
Let $W_{2j}$ be twice the sum of the $2j$th powers of the $2a_i$
minus twice the corresponding sum over the four factors of $B$.
For nonzero real $\alpha_i$ with $\sum\alpha_i=0$ put
$s=-\sum_{i<j}\alpha_i\alpha_j$ and $r=-\alpha_1\alpha_2\alpha_3$
in XIV's coordinates.

Hypothesis $G$ concerns all such rational triples with $\alpha_1=1$
and all lists of positive parts of length at least two. It requires
a polynomial $f\in\Q[x_1,x_2,x_3]$ with
$\prod_{j\in P}W_{2j}=B^2 f(a_1^2,a_2^2,a_3^2)$ and a rational linear
functional $\E$ satisfying
\[
 \E(x^\nu)=\prod_i(2\nu_i+1)!!\,(\alpha_i/4)^{\nu_i}
\]
and the evaluation
\begin{equation}\label{eq:sample}
 p_P(0,r,s)=(r/8)\,\E(f).
\end{equation}
At $t=0$ the Killing form vanishes, so the closed scalar evaluation
vanishes. We use the coefficient after cutting. XV's interpolation
result~\cite[Proposition 24.1]{XV} requires $1\le L\le16$ and weight
at most $L$. Its Gaussian formula~\cite[Proposition 24.2]{XV} restricts
the list length but imposes no weight bound. Sufficiency needs that
formula in every weight.

Here is the translation from the real formula. Exact polynomial
division over $\Q$ gives rational coefficients, and invariance under
each sign change gives a polynomial in the $x_i$.
For a standard three-dimensional Gaussian
radius the density is proportional to $u^2 e^{-u^2/2}$ on $u>0$.
Integration by parts gives $M(j+1)=(2j+3)M(j)$ for its even moments,
with $M(0)=1$ and zero boundary terms. For independent standard
three-dimensional Gaussian radii $U_i$, substitute
$x_i=(\alpha_i/4)U_i^2$. This yields the displayed moments without
choosing square roots.

\section{A basis of moments}
Expanding the signed power sums gives $W_4=24B$ and $W_6=120Bz$
(\texttt{Wheels.signedWheel\_two} and \texttt{Wheels.signedWheel\_three}).
Take $a+2$ copies of $2$ and $b$ copies of $3$, with $a,b\ge0$.
The resulting list $P$ has weight $p=4+2a+3b$ and
\eqref{eq:sample} becomes
\[
 p_P(0,r,s)=24^{a+2}120^b\,(r/8)\,\E(B^{a+b}z^b).
\]
For $p>1$ the quotient by $T$ in weight $p$ is
$r\Q[s,r]_k$ with $k=p-4$, where $s,r$ have degrees $2,3$.
Negative degrees vanish. Our goal is a basis of $\Q[s,r]_k$
consisting of $\E(B^{a+b}z^b)$ for $2a+3b=k$.
We first prove this for $\E(B^aw^b)$ with the same indices.

The symmetric ring on the trace-zero plane is $\Q[s,r]$ by the
elementary symmetric polynomial theorem, since averaging lifts
invariant classes and the trace generates the kernel of restriction.
Equality of homogeneous polynomials of the same degree on this plane
can be tested at $(1,u,-1-u)$ for positive rational $u$.
Indeed a univariate polynomial vanishing there vanishes identically,
and homogeneity extends equality to the dense set $\alpha_1\ne0$.

Put $D_i=x_i\partial_{x_i}$ and
$K=\sum_i x_i\prod_{j\ne i}(D_j+3/2)$.
On $x^\nu$ the $i$th summand has moment
$\frac{\alpha_i}{2}\prod_j(\nu_j+3/2)\E(x^\nu)$, so $\E K=0$.
For $f=z^mB^hw^\ell$ and $\lambda=\ell+3/2$ we have
\begin{align*}
 Kf={}&\lambda(\lambda+m/2)z^{m+1}B^hw^\ell
 -\tfrac{\lambda m}{2}z^{m-1}B^{h+1}w^\ell\\
 &+3m(m-1)z^{m-2}B^hw^{\ell+1}
 -4h(m+h+1/2+3\lambda)z^mB^{h-1}w^{\ell+1}.
\end{align*}
Terms with zero coefficient are omitted. Indeed, extracting $w^\ell$
leaves the operator
\[
 w\sum_{i<j}\partial_i\partial_j+
 \lambda\sum_i x_i(z-x_i)\partial_i+\lambda^2 z.
\]
Use $\partial_iB=4x_i-2z$ and $\partial_i\partial_jB=-2$ for $i\ne j$.
Expanding gives $\sum_{i<j}\partial_iB\,\partial_jB=-4B$ and
$\sum_i x_i(z-x_i)\partial_i B=-12w$, giving the formula.

Set $m=u-1$ for $u>0$. The leading coefficient is positive, so
$\E(Kf)=0$ expresses $\E(z^uB^hw^\ell)$ in terms of moments with
smaller $z$-exponent. The other terms decrease that exponent by
$2,3,1$ and increase that of $w$ by $0,1,1$, respectively.
Recomputing $\lambda$ for each new $\ell$ and repeating shows
that all degree-$k$ symmetric moments lie in
the span of $\E(B^a w^b)$ with $2a+3b=k$, since $z,B,w$ generate
the symmetric polynomials ($e_2=(z^2-B)/4$).
Before restriction the moment map is diagonal with nonzero rational
entries and commutes with permutations. It therefore maps symmetric
polynomials onto symmetric polynomials. After restriction the dimension
is the number of these pairs, proving the basis assertion.

In reducing $B^{a+b}z^b$, the exponent of $w$ reaches $b$ precisely
when each step uses the last term. Its coefficient stays nonzero
because the exponent of $B$ starts at $a+b$ and remains positive
until the last step. This gives a nonzero diagonal entry at
$\E(B^aw^b)$, with other entries at smaller $w$ exponents. Hence
$\E(B^{a+b}z^b)$ also form a basis. For $b=0$ the path is empty,
and for $k=1$ the space is zero.

\section{Generation and necessity}
\begin{proof}[Proof of Theorems~\ref{thm:main}--\ref{thm:necessary}]
First assume $H$ and $G$. Weight one follows from
$d_{(1)}=-2\varphi(1)$. For $x\in V_p$ with $p>1$, Section~3 gives
a linear combination $y$ of the indicated insertions with
$x-y=T(v)$ for some $v\in V_{p-1}$. Expand $v$ by induction.
To obtain $T(v)$, append $1$ to each list and multiply its
coefficient by $-1/(4(p-1))$. This uses no cancellation of $T$.
Thus the connected insertions span each $V_p$, proving
Theorem~\ref{thm:connected}. The partition formula recovers each
insertion from full closures on sublists. The symmetric algebra is
therefore generated by the specified full closures, preserving weight.

For necessity assume only $H$ and generation. Project in weight $p$
to the linear part $V_p$ of the symmetric algebra and then reduce
modulo $TV_{p-1}$. Products of two positive-weight classes die,
and a single full closure gives its connected insertion. The constant
in insertion degree zero forces $1\in S$. In weight thirteen every
list containing $1$ dies by the appending rule. In degree twelve
the monomials $r^4$ and $r^2s^3$ are independent, so at least two
different multisets of total weight thirteen must remain. A single
remaining half-size yields at most one multiset. Hence $S=\{1,i,j\}$
with $2\le i<j$. Two distinct pairs of nonnegative multiplicities satisfy
\[
 ia+jb=ic+jd=13,\qquad b<d .
\]
Here $j\le13$ and $1<i<13$, so primality gives $b\ge1$ and
$\gcd(i,j)=1$. Consequently $i\mid d-b$, whence
$13\ge jd\ge j(i+1)$. For $i\ge3$ this is at least sixteen.
Thus $i=2$, $j\le4$, and parity forces $j=3$. This proves
Theorem~\ref{thm:necessary} and completes Theorem~\ref{thm:main}.
\end{proof}

\section{Consequences under the same hypotheses}
We now apply the algebraic results to diagrams by hand. Take
$V=\Lambda$, $T$ multiplication by $t$ and $\varphi$ the presentation
map. The homogeneous quotient gives the direct sum. Permuting wheels
permutes the pairings bijectively, so we can choose one homogeneous
lift per multiset and set unused entries to zero. For $g$ take the
product of XIV's special linear and orthosymplectic factors, for $k_0$
the exceptional factor and for $l_0$ the substituted relation $L$.
The common factor in XIV's relations gives the required kernel
containment. XV supplies the wheel rules and, by the translation in
Section~\ref{sec:input}, the sample identity. Thus under these inputs
$\operatorname{cl}$ takes the spanning family of
Theorem~\ref{thm:connected} to the $D_P$ spanning
$\mathcal A_p^{\rm conn}$ in every positive weight. By the partition
formula the corresponding $C_P$ generate $\mathcal A$. Even without
the Gaussian identity, generation by a set of at most three positive
half-sizes forces that set to be $\{1,2,3\}$ by
Theorem~\ref{thm:necessary}.

For integral homology three-spheres, values on products of $C_P$ with
parts $1,2,3$ and total weight $p$ determine the order-$3p$ symbol
of a rational finite type invariant, its class modulo lower order.
In the algebraically split link filtration $F$, Lê's $\Omega$
identifies the symbol space with $(\mathcal A_p)^*$
\cite[arXiv version, Theorems 4.1(b) and 4.4(b)]{Le}.
Indeed the graded algebra identification for $F_{3p}/F_{3p+3}$
passes to $F_{3p}/F_{3p+1}$ since the quotient has the same finite
dimension. Extend each weight-$p$ functional by zero in other weights.
For $p>0$, single full closures suffice if both functionals being
compared vanish on products of positive degrees. Additive invariants
have this property, since additivity kills the connected sum product
of two augmentation-zero combinations. At $p=0$, test the empty
graph. Lower orders require separate data.

Nieper-Wißkirchen proved Sawon's linearity conjecture~\cite{Sawon}
for connected diagrams in the polywheel algebra
\cite[Theorem 3]{N}. Under the full inputs, generation removes this
membership condition. Let $S^{[n]}$ be the Hilbert scheme of $n$
points on a K3 surface $S$. For an abelian surface $A$, let $A^{[[n]]}$
be the generalized Kummer variety, the zero fiber of the summation
map $A^{[n]}\to A$, of dimension $2n-2$. Normalize the respective
surface forms by $\int_S\sigma\bar\sigma=1$ and
$\int_A\sigma\bar\sigma=1$ and write $\sigma$ also for the induced
forms. For connected $\Gamma$ with $2k$ vertices the coefficient
of $[\bar\sigma]^k$ in the Rozansky--Witten class is
\[
 \begin{cases}
 a_\Gamma n+c_\Gamma &\text{on } S^{[n]},\ n\ge k,\\
 a_\Gamma n &\text{on } A^{[[n]]},\ n>k.
 \end{cases}
\]

Apply Nieper-Wißkirchen's recursion~\cite[\S6.2, (94)--(95)]{N} to
partitions $\lambda$ of $k$ with parts $1,2,3$. For $X=S^{[k]}$ or
$A^{[[k+1]]}$, both of dimension $2k$, the coefficient for
$\widetilde C_\lambda$ is
\[
 \frac{\int_X\prod_{j\in\lambda}s_{2j}}
 {k!\int_X\exp(\sigma+\bar\sigma)},\qquad
 s_{2j}=(2j)!\operatorname{ch}_{2j}(T_X),
\]
by~\cite[Proposition 18 and (81)--(82)]{N}, retaining the factorial
from the definition. Each part occurs with its multiplicity.
Subtract the products of $\widetilde D$ for partitions of the positions
with several blocks, using lower weights and multiplicativity on these
irreducible targets within the dimension bound~\cite[Remark 12]{N}.
This gives the value for $\widetilde D_\lambda$. Multiply it by
$(-1)^{\ell(\lambda)}$ to obtain the value for $D_\lambda$.
Expand $\Gamma$ in the $D_\lambda$ by Theorem~\ref{thm:connected}
and take the corresponding linear combinations on the two families.
The resulting values $u_S,u_A$ give $a_\Gamma=u_A/(k+1)$ and
$c_\Gamma=u_S-ka_\Gamma$. Thus products of $s_2,s_4,s_6$ and volume
data from both series in every weight through $k$ suffice recursively.

\section{Formal verification}
Lean proves the three algebraic implications for the graded data in
Section~\ref{sec:input}. In \texttt{Wheels.Series}, $H$ is
\texttt{WheelRules} and $G$ is \texttt{Samples}.
With both, \texttt{classification} proves Theorem~\ref{thm:main}
for a set of at most three positive half-sizes and
\texttt{all\_connected} proves Theorem~\ref{thm:connected} in each
positive weight. With $H$ alone, \texttt{necessary\_sizes} proves
Theorem~\ref{thm:necessary} assuming generation.

Independently, \texttt{Wheels.moment\_basis} gives the basis on the
parameter curve with the factor $r/8$ included.
The homogeneous span and the two tests for supported functionals
are \texttt{weight\_spanning}, \texttt{symbol\_test} and
\texttt{primitive\_symbol\_test}. The last test requires positive
weight and two primitive functionals. The graph quotient and pairing
identification, passage from the cited inputs to the graded data
and rational moment identities, and both applications are written
arguments. The accompanying Lean project includes the statements
and axiom queries. Follow the README to reproduce the checks.

\end{document}